\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Universal Lower Bounds for Dirichlet Eigenvalues and Rigidity of Spectral Clusters}}
\newtheorem{theorem}{Theorem}
\newcommand{\suppfile}[2]{#2}
\begin{document}
\title[Lower bounds for Dirichlet eigenvalues]{Universal Lower Bounds for Dirichlet Eigenvalues and Rigidity of Spectral Clusters}
\author{Luca Blanchi}
\date{December 16, 2026}
\subjclass[2020]{Primary 35P15; Secondary 35J05}
\keywords{Dirichlet eigenvalues, P\'olya's conjecture, spectral stability}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
By coupling Fourier currents at two spectral cutoffs, we obtain universal lower bounds for individual Dirichlet eigenvalues in dimensions two through ten. In dimensions two and three the coefficients relative to the Weyl approximation are $0.76451947$ and $0.80118481$, respectively. In every dimension $d\ge2$ we determine the sharp limiting volume per eigenvalue when, after scaling to $\lambda_k=1$, the mean of the first $k$ eigenvalues tends to one. A union of $k$ disjoint congruent balls attains the bound. Near minimizers approach disjoint unions of congruent balls in relative measure. Their normalized counting functions and heat traces converge to those of a single ball at continuity points and positive times, respectively.
\end{abstract}
\maketitle

\section{Individual eigenvalues and spectral clusters}

Let \(\lambda_{k}\) be the \(k\)th Dirichlet eigenvalue, counted with multiplicity, of an open set \(\Omega \subset \mathbb{R}^{d}\) of finite positive volume \(A\). We use the form domain \(H_{0}^{1}(\Omega)\). With \(\omega_{d}\) the unit ball volume and \(W_{d} = (2\pi)^{2}\omega_{d}^{- 2/d}\), Pólya's conjecture \cite{ref1} reads \(\lambda_{k} \geq W_{d}(k/A)^{2/d}\). It holds for tiling domains and balls \cite{ref1,ref4}, and a proof has been reported for bounded simply connected planar domains \cite{ref5}. For general open sets Berezin--Li--Yau \cite{ref2,ref3} gives

\[
  \sum_{i \leq k}\lambda_{i} \geq \frac{d}{d + 2}W_{d}A^{- 2/d}k^{1 + 2/d}.\tag{1.1}
\]

\begin{theorem}[Individual eigenvalues]\label{thm:individual}
For \(2\le d\le 10\) and every \(k\ge1\), with \(c_d\) as in the last column below,
\[
 \lambda_k \ge c_d W_d(k/A)^{2/d}.\tag{1.2}
\]
The middle column lists the bounds of Uyar \cite[Table 1]{ref17}.
\[
\begin{array}{c|cc}
d & \text{Uyar} & c_d\\ \hline
2&0.72532285&0.76451947\\
3&0.78224749&0.80118481\\
4&0.82205650&0.83649181\\
5&0.85005389&0.86110877\\
6&0.87062891&0.87920225\\
7&0.88640800&0.89299525\\
8&0.89876011&0.90384108\\
9&0.90883525&0.91262499\\
10&0.91710296&0.91989691
\end{array}
\]
\end{theorem}

Write \(m_k=(\lambda_1+\cdots+\lambda_k)/(k\lambda_k)\). In the plane Speciel \cite[Theorem 1]{ref6} proved \(A\lambda_k/(4\pi k)\ge 2m_k/(4m_k-1)\ge 2/3\). Wang and Xie \cite[Theorem 4.1 and Remark 4.3]{ref7} obtained a variational bound with planar trial value \(0.681188\). Uyar \cite[Proposition 3.1]{ref17} improved their optimized bound strictly in every dimension by retaining a signed Fourier moment. We use the transition measures, divided differences and Fourier Gram matrices of his stronger bound \cite[Theorem 1.1]{ref17}.

Our starting point is that a pair of eigenfunctions with energies \(X<z<Y\) contributes to the Fourier current at energy \(z\) with multiplier \(1-2(z-X)/(Y-X)\). A pair crossing two cuts contributes to both currents. Their joint Gram matrix retains the product of the two multipliers, which separate estimates would lose. We use the cuts \(0.9\lambda_k\) and \(\lambda_k\), together with differential identities for weighted Fourier sums. Sections 2--4 give the proof and the rational calculation of the constants.

The universal bounds in Theorem~\ref{thm:individual} were subsequently improved in \cite{ref18} by a different method based on transverse Fourier multipliers, yielding the planar coefficient $0.9522395$.

We next consider the regime in which the first \(k\) eigenvalues nearly coincide. Dilate to \(\lambda_{k} = 1\) and let \(B\) be the ball whose first Dirichlet eigenvalue equals one. Its radius and volume are \(r_{d} = j_{d/2 - 1,1}\) and \(V_{d} = \omega_{d}r_{d}^{d}\), where \(j_{\nu,1}\) is the first positive zero of \(J_{\nu}\). A disjoint union of \(k\) copies of \(B\) has all its first \(k\) eigenvalues equal to one. We show that this example gives the sharp limiting volume per eigenvalue and characterize near equality.

\begin{theorem}[Concentration]\label{thm:cluster} For \(d \geq 2\), in the original scale, with \(\varepsilon = 1 - m_{k}\),
\[
  \frac{A\lambda_{k}^{d/2}}{k} \geq V_{d} - C_{d}\varepsilon^{2/(8 + 5d)}\log^{2(d + 2)/(8 + 5d)}(2/\varepsilon).
\]
The error is zero at \(\varepsilon = 0\) and the constant depends only on dimension. In particular the sharp limiting planar coefficient as \(m_{k} \rightarrow 1\) is \(j_{0,1}^{2}/4\).\end{theorem}

\begin{theorem}[Rigidity]\label{thm:rigidity} Suppose \(m_{k_{n}} \rightarrow 1\) and \(|\Omega_{n}|\lambda_{k_{n}}^{d/2}/k_{n} \rightarrow V_{d}\). After dilation to \(\lambda_{k_{n}} = 1\) there are unions \(U_{n}\) of \(M_{n}\) disjoint balls of a common radius \(r_{n}\) such that
\[
  M_{n}/k_{n} \rightarrow 1,\quad r_{n} \rightarrow r_{d},\quad\frac{|\Omega_{n} \bigtriangleup U_{n}|}{|\Omega_{n}|} \rightarrow 0.
\]
Moreover \(N_{\Omega_{n}}(E)/k_{n} \rightarrow N_{B}(E)\) at every continuity point of the ball counting function \(N_{B}(E) = \#\{ j:\lambda_{j}(B) \leq E\}\). The normalized heat traces converge at every positive time.\end{theorem}

The proofs of Theorems 2 and 3 in §§5--6 are independent of Theorem 1. A small mean deficit allows a few eigenvalues far below \(\lambda_k\). Spatial localization controls their contribution in §5. In §6 we select disjoint regions carrying almost all the mass of suitable linear combinations of low eigenfunctions. Faber--Krahn stability applied to their superlevel sets then recovers the balls. For spectral stability near one ball and two equal balls, respectively, see \cite{ref11,ref16}.

\section{Commutator and Fourier identities}

\subsection{Normalization}

First suppose that \(\Omega\) is bounded and dilate it so that \(\lambda_k=1\). Write \(D_\Omega\) for the Dirichlet Laplacian. Set
\[
 \sigma=d/2,\qquad \kappa=\frac{(2\pi)^d}{\omega_d A},\qquad M=\kappa k,\qquad
 \mathcal I(f)=\frac{1}{\omega_d}\int_{\mathbb R^d}f(\xi)\,d\xi .
\]
Then \(\lambda_k/[W_d(k/A)^{2/d}]=M^{-1/\sigma}\). By (1.1),
\(M\le(1+1/\sigma)^\sigma\le C_0\), where we take \(C_0=2\) for \(d=2\) and \(C_0=3\) otherwise. For an unbounded set of finite volume, exhaust by \(\Omega\cap B_R\). For each fixed index the eigenvalues decrease to those of \(\Omega\) by min--max and density of compactly supported smooth functions in \(H_0^1(\Omega)\).

Choose a real orthonormal eigenbasis and project onto its first \(k\) members by \(P\), allowing a split eigenspace. At frequency \(\xi=r\theta\), \(|\theta|=1\), let \(e=A^{-1/2}\exp(i\xi\cdot x)\) and \(q=Pe\). Plancherel gives \(\mathcal I(\|q\|^2)=M\). We shall bound this integral using the momentum within the range of \(P\) and the transitions across its spectral cutoff.

\subsection{Compressed momentum and transitions}

Take the inner product conjugate-linear in its first entry. On the complex span of the first \(k\) eigenfunctions let \(D = \operatorname{diag}(\lambda_{1},\ldots,\lambda_{k})\), \(T_{a} = - i\partial_{a}\), \(M_{a} = PT_{a}P\) and \(K = \sum_{a}M_{a}^{2}\). Compression of the Dirichlet form gives

\[
  0 \preccurlyeq K \preccurlyeq D \preccurlyeq I.\tag{2.1}
\]

For \(b_{ij} = \sum_{a}|\langle u_{j},T_{a}u_{i}\rangle|^{2}\), symmetry and completeness give \(b_{ij} = b_{ji}\) and \(\sum_{j}b_{ij} = \lambda_{i}\). Multiplication by \(x_{a}\) preserves the form domain on a bounded open set. The weak eigenvalue equation gives

\[
  \left( D_{\Omega} - \lambda_{i} \right)\left( x_{a}u_{i} \right) = - 2\partial_{a}u_{i}.\tag{2.2}
\]

Equal-energy momentum entries therefore vanish. Testing with \(x_{a}^{2}u_{i}\) gives \(\mathfrak{a}_{\Omega}\left\lbrack x_{a}u_{i} \right\rbrack - \lambda_{i} \lVert x_{a}u_{i}\rVert^{2} = 1\) for each coordinate, where \(\mathfrak{a}_{\Omega}\lbrack u\rbrack = \lVert \nabla u\rVert^{2}\). Expansion in the eigenbasis and summation give \cite{ref6,ref12,ref13}

\[
  \sum_{j:\lambda_{j} \neq \lambda_{i}}\frac{b_{ij}}{\lambda_{j} - \lambda_{i}} = d/4=\sigma/2.\tag{2.3}
\]

\noindent\textbf{Crossing the spectral cut.} Put \(Q = I - P\), \(D_{Q} = D_{\Omega}|_{\text{Ran }Q}\), \(W = I - D\) and \(R_{a} = QT_{a}P\). Thus \(D_{Q} \succcurlyeq I\) and \(\sum_{a}R_{a}^{\ast}R_{a} = D - K\). In the sum of (2.3) over \(i \leq k\) the internal terms cancel in pairs. Consequently the weights
\[
  \nu_{ij} = \frac{2\kappa b_{ij}}{Y - X},\quad X = \lambda_{i},\quad Y = \lambda_{j}\quad(i \leq k < j)
\]
sum to \(\sigma M\), with zero weight at ties. Denote the resulting measure by \(\nu\). Put \(w=1-X\), \(t=1/Y\) and
\[
 \gamma_{p,l}=\int w^p t^l\,d\nu,\qquad 0\le p\le5,\quad -1\le l\le2 .
\]
For a polynomial \(F\), multiply (2.3) by \(2\kappa F(\lambda_i)\) and sum over the first \(k\) indices. Pairing internal orientations gives Uyar's divided-difference identity \cite[Eq. (9)]{ref17}
\[
 \int F(X)\,d\nu=\sigma\kappa\operatorname{Tr}F(D)
 +\kappa\sum_{i,j\le k} b_{ij}
 \frac{F(\lambda_i)-F(\lambda_j)}{\lambda_i-\lambda_j}.\tag{2.4}
\]
Terms at ties vanish. Since \(\int(Y-X)\,d\nu=2\kappa\operatorname{Tr}(D-K)\le2M\), all the retained moments are between zero and \((\sigma+2)C_0\).

\subsection{Inverse energies and two spectral cuts}

The row operator with entries \(T_a D_\Omega^{-1/2}\) is a contraction in every dimension. Indeed, extend \(v_a=D_\Omega^{-1/2}g_a\) by zero. Fourier transformation and Cauchy--Schwarz give
\[
 \Big\|\sum_a T_a v_a\Big\|^2\le\sum_a\|\nabla v_a\|^2=\sum_a\|g_a\|^2 .
\]
Consequently the following operator is a positive contraction \cite{ref17}.
\[
 \mathcal B=I-\sum_a(T_aD_\Omega^{-1/2})(T_aD_\Omega^{-1/2})^* .
\]
\noindent\textbf{Planar trace estimate.} For this paragraph only assume \(d=2\). In the real eigenbasis let \(a_{i} = \langle u_{i},\mathcal{B}u_{i}\rangle/\lambda_{i}\). The trace estimate of Speciel \cite{ref6} takes the form \(\sum_{i}a_{i} \leq |\Omega|/(4\pi)\). Indeed, off equal energies put
\[
  h_{ij} = \left( 1/\lambda_{i} + 1/\lambda_{j} \right)b_{ij}/\left( \lambda_{j} - \lambda_{i} \right)
\]
and put it equal to zero otherwise. Equation (2.3) yields \(\sum_{j}h_{ij} = 1/\lambda_{i} - \sum_{j}b_{ij}/\left( \lambda_{i}\lambda_{j} \right) = a_{i}\). Since \(\sum_{j}b_{ij} = \lambda_{i}\), it follows that \(\sum_{j}\left( \lambda_{j} - \Lambda \right)h_{ij} = 2 - \Lambda a_{i}\). Multiply by \(\left( \Lambda - \lambda_{i} \right)_{+}\) and sum over \(i\). Antisymmetry cancels the internal terms and the crossing terms are nonnegative. Hence
\[
  \sum_{i}\left( 1 - \lambda_{i}/\Lambda \right)_{+}a_{i} \leq 2\Lambda^{- 2}\sum_{i}\left( \Lambda - \lambda_{i} \right)_{+} \leq |\Omega|/(4\pi),
\]
by the planar Berezin bound \cite{ref2}. Monotone convergence gives the estimate. Summing \(h_{ij}\) over \(i \leq k\) in the same way gives \(\int(1/X + 1/Y)\,d\nu \leq 2\). In particular \(\sum_{p = 0}^{5}\gamma_{p,0} + \gamma_{0,1} \leq 2\). These inequalities hold for each spectral prefix, a fact we shall use at both cutoffs.

\noindent\textbf{Two cuts of the spectrum.} Fix \(a = 9/10\) and split \(P = P_{A} + P_{B}\), where \(P_{A}\) projects onto energies below \(a\). Write \(P_{C} = I - P\), \(\kappa = M/k\) and \(q_{S} = P_{S}e\), with \(e\) the normalized plane wave. For \(S = A,B\), set \(f_{S} = \lVert q_{S}\rVert^{2}\) and let \(m_{S},e_{S},v_{S}\) be \(\kappa\) times the traces of \(I,D,D^{2}\) over \(S\). On each upward transition define a measure with atom
\[
  d\beta = \frac{2\kappa Yb_{ij}}{Y - X},\quad(X,t) = \left( \lambda_{i},1/\lambda_{j} \right).
\]
The supports for \(AB,AC,BC\) lie in \(\lbrack 0,a\rbrack \times \lbrack 1,1/a\rbrack\), \(\lbrack 0,a\rbrack \times \lbrack 0,1\rbrack\) and \(\lbrack a,1\rbrack \times \lbrack 0,1\rbrack\). Ties carry zero weight. For \(S = A,B\) write \(g_{S} = \kappa\sum_{i,j \in S}b_{ij}\) and \(h_{S} = \kappa\sum_{i,j \in S}\lambda_{j}b_{ij}\). To sum (2.3) on a band \(S\), multiply the equation for \(i\) by \(2\kappa\lambda_{i}^{j}\), \(j = 0,1,2\). On an outgoing transition the contribution is \(X^{j}td\beta\). On an incoming transition it is \(- Y^{j}td\beta\), since the index in \(S\) is now the upper endpoint. The two orientations of an internal pair cancel for \(j = 0\). For \(j = 1,2\) their sums over the band are \(- g_{S}\) and \(- 2h_{S}\) by symmetry. Thus
\[
  \left( \sigma m_{S},\sigma e_{S} + g_{S},\sigma v_{S} + 2h_{S} \right) = \int_{\text{out}}\left( t,Xt,X^{2}t \right)d\beta - \int_{\text{in}}(t,1,1/t)d\beta.
\]
At each cut \(\int d\beta\le(\sigma+2)C_0\) by the same estimate as for \(\int Y\,d\nu\), applied to the corresponding prefix. In the plane only, the trace estimate also yields \(\int(t/X+t^2)\,d\beta\le2\) at each cut. The moments \(\gamma_{j,l}\) integrate \((1-X)^jt^{l+1}\) over \(AC+BC\).

\section{Fourier moments and transport}

\subsection{Gram matrices}

Let \(e_Q=Qe\) and take real parts in all Gram matrices. For the zero extensions of the low eigenfunctions, Plancherel gives

\[
  \mathcal{I}(qq^{\ast}) = (M/k)I_{P},\quad\mathcal{I}(\xi_{a}qq^{\ast}) = (M/k)M_{a},\quad\mathcal{I}(r^{2}qq^{\ast}) = (M/k)D.\tag{3.1}
\]

The entries of \(q\) are \((2\pi)^{d/2}\overline{{\hat{u}}_{j}}/\sqrt{|\Omega|}\) in the unitary convention. Thus the three identities express orthonormality, momentum and energy, respectively.

Set \(v_{i} = W^{i}q\). To track the low spectral energy, retain the occupation \(U_{i} = \langle q,v_{i}\rangle\), the current \(H_{ij} = \text{Re}\langle v_{i},M_{\theta}v_{j}\rangle\), and \(K_{ij}^{p} = \sum_{a}\text{ Re}\langle M_{a}v_{i},W^{p}M_{a}v_{j}\rangle\). A subscript \(\theta\) contracts the coordinate index with the unit frequency direction. The remaining fields are entries of Gram matrices. In the following list the vector after the comma occupies the final row and column, denoted by \(\ast\):

\begin{itemize}
\item
  In the low space, \(L\) uses \(\left( D^{- 1/2}M_{a}v_{i} \right)_{a}\), \(\left( r\theta_{a}D^{- 1/2}q \right)_{a}\).
\item
  In the complementary space, \(G_{n}\) uses \(\left( D_{Q}^{- n/2}R_{a}v_{i} \right)_{a}\), \(\left( \theta_{a}D_{Q}^{- n/2}e_{Q} \right)_{a}\), for \(n = 0,1,2\).
\end{itemize}

Integration by parts against \(e\) gives \(G_{0,i \ast} = rU_{i} - H_{i0}\); its other entries are \(G_{0,ij} = U_{i + j} - U_{i + j + 1} - K_{ij}^{0}\) and \(G_{0, \ast \ast} = 1 - U_{0}\). Here and below \(G_{n,ij}\) denotes entry \((i,j)\) of \(G_{n}\).

Equation (3.1) permits the following reductions. Integration of \(K_{ij}^{p}\) gives \((M/k)\sum_{a}\text{ Tr}\left( W^{i + j}M_{a}W^{p}M_{a} \right)\), symmetric in \(i + j\) and \(p\). Integration of \(rH_{ij}\) gives the same trace with powers \(i,j\). An \(r^{2}\) factor on a leading-block entry inserts \(D = I - W\) on the Fourier vector, hence subtracts the entry with one low index incremented. The mixed first-moment formula gives \(\mathcal{I}(rG_{n,i \ast}) = \mathcal{I}(G_{n,i0})\) for \(n = 1,2\): apply Plancherel to the cross element between a low eigenfunction and \(D_{Q}^{- n}R_{a}W^{i}u_{j}\), which belongs to the form domain. Likewise \(\mathcal{I}(L_{i \ast}) = \mathcal{I}(L_{i0})\) and \(\mathcal{I}(L_{\ast \ast}) = M\).

Two identities couple these Fourier integrals to the transitions. For \(p = i + j\), expanding the trace of the high Gram block gives
\[
  2\mathcal{I}(G_{n,ij}) = \gamma_{p,n - 1} - \gamma_{p,n} + \gamma_{p + 1,n},
\]
since \(Y - X = Y - 1 + w\). Weighting (2.3) by \(w^{p}\) instead gives \(\gamma_{p,0} = \sigma\mathcal{I}(U_{p}) - (M/k)\sum_{h = 0}^{p - 1}\sum_{a}\text{ Tr}\left( W^{h}M_{a}W^{p - 1 - h}M_{a} \right)\), with an empty sum for \(p = 0\). Each trace here is one of the integrated \(K\) entries. In dimension two, \(\mathcal{I}(U_{p} - L_{ij} - G_{1,ij}) = (M/k)\text{Tr}\left( W^{p}P\mathcal{B}P \right)\); partial sums over \(p\) are at most one by §2.3 and \(\sum_{p}W^{p} = D^{- 1}\).

\subsection{Filtered derivatives in frequency}

Write \(X_{a} = Px_{a}P\), \(Z_{a} = Qx_{a}P\), and \(\lbrack A,B\rbrack = AB - BA\). On crossing pairs let \(\left( S_{a} \right)_{ji} = \left( R_{a} \right)_{ji}/(Y - X)\), zero on equal energies. The coordinate commutator gives \(\left\lbrack W,X_{a} \right\rbrack = 2iM_{a}\) and \(D_{Q}Z_{a} - Z_{a}D = - 2iR_{a}\). Every equal-energy crossing has \(X = Y = 1\). Consequently
\[
  Z_{a}W^{p} = - 2iS_{a}W^{p}\quad(p \geq 1),
\]
even when the cutoff splits an eigenspace. The unfiltered position matrix may have a nonzero equal-energy block.

Differentiate \(q\) to obtain \(\partial_{\xi_{a}}q = iX_{a}q + iZ_{a}^{\ast}e_{Q}\). Put \(J_{a} = \langle v_{p},M_{a}v_{p}\rangle\) for \(p \geq 1\). The density and current equations are

\[
  \partial_{\xi_{a}}U_{p} = - 2\sum_{h = 0}^{p - 1}\text{ Re}\langle v_{h},M_{a}v_{p - 1 - h}\rangle - 4\text{ Re}\langle e_{Q},S_{a}v_{p}\rangle.\tag{3.2}
\]

\[
  \text{ div }J = dU_{2p} - 4\sum_{h = 0}^{p - 1}K_{hp}^{p - 1 - h} - 4\sum_{a}\text{ Re}\langle R_{a}v_{p},S_{a}v_{p}\rangle - 4\text{ Re}\langle e_{Q},\sum_{a}S_{a}W^{p}M_{a}v_{p}\rangle.\tag{3.3}
\]

For (3.2), expand \(\left\lbrack W^{p},X_{a} \right\rbrack\) by the product rule. For (3.3), apply the rule to \(\left\lbrack W^{p}M_{a}W^{p},X_{a} \right\rbrack\). The two end terms give the sum of \(K\) entries. In the middle use \(\left\lbrack M_{a},X_{a} \right\rbrack = - iI - R_{a}^{\ast}Z_{a} + Z_{a}^{\ast}R_{a}\), obtained by compressing \(\left\lbrack T_{a},x_{a} \right\rbrack = - iI\). Substitution of the filtered position identity gives the third term, and differentiating the external Fourier vector gives the last. Boundedness of \(\Omega\) justifies differentiating the plane wave in \(L^{2}\).

Expand \(S_{a}W^{p}\) as \(\sum_{h = 0}^{N - 1}D_{Q}^{- h - 1}R_{a}D^{h}W^{p} + S_{a,p,N}\). Here \(N = 0,1,2\) and empty sums are zero. Entrywise this is the finite geometric series for \(1/(Y - X)\) with remainder multiplier \(w^{p}X^{N}t^{N}/(Y - X)\) on \(R_{a}\). Put \(F_{p,N} = \left( D_{Q}^{1/2}S_{a,p,N}q \right)_{a}\), with squared norm integrated by \(\mathcal{I}\). Plancherel and the definition of the crossing measure give

\[
  16\langle F_{p,N},F_{j,L'}\rangle = 8\int \frac{w^{p + j}X^{N + L'}t^{N + L'}}{1 - Xt}\,d\nu.\tag{3.4}
\]

For the unweighted vectors obtained by omitting \(D_{Q}^{1/2}\) there is an extra factor \(t\) on the right. The denominator is positive on the support of the crossing measure. Writing \(f_{p,N} = w^{p - 1/2}X^{N}t^{N}\), the right side is a Gram matrix with weight \(w/(1 - Xt)\). This weight is at most one and, by convexity in \(t\), at most \(w + Xt\). Replacing the weight in the integral of \(ff^{T}\) gives an upper bound in positive semidefinite order for every signed combination of filters.

\subsection{Weak transport inequalities}

Test (3.2) with \(g(r)\theta\) and (3.3) with \(\varphi(r)\), both compactly supported. After integration by parts the derivative terms on the left are \(\mathcal{I}(U_{p}(g' + (d-1)g/r))\) and \(\mathcal{I}(\varphi'H_{pp})\) with the signs chosen below. Write \(L_{d}(g),L_{c}(\varphi)\) for the two residuals: move the known terms across the equality and replace \(S_{a}W^{p}\) in the external density term and the \(R_{a}v_{p}\) term by its first \(N\) series terms. Keep the final term of (3.3) unexpanded. Equivalently, writing real pairings integrated over frequency, the residuals are
\[
  L_{d}(g) = 4\langle F_{p,N},B_{g}\rangle,\quad L_{c}(\varphi) = 4\langle F_{p,N},C_{\varphi}\rangle + 4\mathcal{I}(\varphi\text{ Re}\langle e_{Q},\sum_{a}S_{a}W^{p}M_{a}v_{p}\rangle).
\]
The subtracted series terms use only \(G_{1},G_{2}\) because \(D = I - W\).

Write \(B_{g} = \left( g\theta_{a}D_{Q}^{- 1/2}e_{Q} \right)_{a}\) and \(C_{\varphi} = \left( \varphi D_{Q}^{- 1/2}R_{a}v_{p} \right)_{a}\). For the last term of (3.3), the column operator \(\left( M_{a}W^{p} \right)_{a}\) has squared norm at most \(c_{p} = \max\limits_{0 \leq x \leq 1}x(1-x)^{2p} = (2p)^{2p}/(2p + 1)^{2p + 1}\) since \(K \preccurlyeq D\). Composition with the row \(\left( D_{Q}^{1/2}S_{a}W^{p} \right)_{a}\) therefore costs at most \(\sqrt{c_{p}}\) times its Hilbert--Schmidt norm. Plancherel converts this estimate to the integrated squared norm.

Let \(E_N\) bound \(2\|F_{p,N}\|^2\). By (3.4) we may use
\[
 E_N=\int w^{2p-1}
 \begin{cases}
 w+Xt & N=0,\\
 X^{2N}t^2 & N=1,2
 \end{cases}
 \,d\nu ,
\]
since \(t^{2N}\le t^2\) for \(N\ge1\). If \(2p-1=5\) replace \(w+Xt\) by one. For an unweighted unexpanded remainder use \(\int w^{\min(2p-1,5)}t\,d\nu\). For \(a,b>0\), Cauchy--Schwarz and Young's inequality now give
\[
  |L_{d}(g) + L_{c}(\varphi)| \leq aE_{N} + bE_{0} + \frac{2}{a}\lVert B_{g} + C_{\varphi}\rVert^{2} + \frac{2c_p}{b}\mathcal{I}(\varphi^{2}G_{1, \ast \ast}).
\]
The mixed term in the squared norm is \(2\mathcal{I}(g\varphi G_{1,p \ast})\). Testing the two equations separately gives the corresponding individual bounds (omit the second remainder for density). For unweighted tests replace the squared test norms by the corresponding \(G_{0}\) entries. For several density filters one may instead form the joint Gram matrix of \(4F_{p,N}\) and the test vectors \(B_{g}\), enlarging its first diagonal block by (3.4). These formulas produce the fixed and variable test inequalities used below.

\section{Coupling two spectral cutoffs}

\subsection{Pointwise matrix constraints}

We first impose positivity at each frequency (§4.1), then integrate over radial cells (§4.2). The two spectral cutoffs share the resulting moments (§4.3). Finally we bound their total mass by a rational linear combination of the constraints (§4.4).

We retain \(U_{0},\ldots,U_{5}\), the \(H_{ij}\) with \(0 \leq i \leq 2\), \(i \leq j \leq 4\) (using symmetry), \(K_{ij}^{p}\) with \(0 \leq p \leq 4\) and \(0 \leq i,j \leq 2\), and the three symmetric matrices \(L,G_{1},G_{2}\) with indices \(0,1,2, \ast\). This gives 78 real fields. The pointwise inequalities are obtained by taking the following Grams and compressions.

\begin{itemize}
\item
  The moment matrices in \(U\) are Grams of \(v_{i}\) with weights \(W\) and \(I - W\). Joint Grams of \(\left( W^{h}M_{a}v_{i} \right)_{a}\) and \(\left( \theta_{a}v_{j} \right)_{a}\) give the blocks in \(K,H,U\); inserting \(W(I - W)\) in the first block gives the localizing inequality. All powers are restricted to the index ranges above.
\item
  For \(p = 0,\ldots,4\), compress \(I - \sum_{a}T_{a}P\left( \sum_{h = 0}^{p}W^{h} \right)PT_{a}^{\ast}\) to the vectors \(v_{i},e\). This operator dominates \(\mathcal{B}\) by \(\sum_{h = 0}^{p}W^{h} \preccurlyeq D^{- 1}\). For the full \(\mathcal{B}\) the resulting Gram has entries \(U_{i + j} - L_{ij} - G_{1,ij}\), \(U_{i} - L_{i \ast} - rG_{1,i \ast}\) and \(1 - L_{\ast \ast} - r^{2}G_{1, \ast \ast}\). In particular \(r^{2}\sum_{h = 0}^{4}U_{h} \leq 1\).
\item
  In the high space take the joint Gram of the defining vectors of \(G_{0}\) and their images by \(D_{Q}^{- 1}\). Its blocks are \(G_{0},G_{1},G_{2}\); also \(G_{0} \succcurlyeq G_{1} \succcurlyeq G_{2}\). In the low space take the joint Gram of the defining vectors of \(L\) and the vectors \(\left( D^{1/2}M_{a}v_{i} \right)_{a}\), \(\left( \theta_{a}D^{1/2}q \right)_{a}\). The inequality \(D^{- 1} \succcurlyeq \sum_{h = 0}^{4}W^{h}\) gives the corresponding lower bound on \(L\), retaining the factor \(r\) on its final vector. The low-space Gram weighted by \(W - W^{2}\) is positive as well.
\item
  The transition moments are integrals against the positive measure \(Y\,d\nu\) on \((w,t) \in \lbrack 0,1\rbrack^{2}\). Integrating squares of polynomials, with weights made of nonnegative powers of \(w,t,1 - w,1 - t\), gives the scalar finite differences and the moment matrices in the model.
\end{itemize}

\subsection{Radial cells and the infinite tail}

After angular averaging the radial measure is \(d\,r^{d-1}\,dr\). In the plane the endpoints are \(13j/50\) for \(0\le j\le10\), followed by \(3,4,6,10\). For \(d\ge3\) they are zero followed by \(1+(j-6)/(2d)\) for \(1\le j\le12\). Write \(R\) for the last endpoint. On a cell \([l,u]\) of length \(s\) put \(z=(r-l)/s\). Store the integrals of each field against \(B_i(z)=\binom2i z^i(1-z)^{2-i}\), \(i=0,1,2\). Binomial expansion gives
\[
 \int_l^u B_i(z)\,d\,r^{d-1}\,dr
 =d s\binom2i\sum_{j=0}^{d-1}
 \frac{\binom{d-1}j l^{d-1-j}s^j}{(j+3)\binom{j+2}{i+j}} .
\]
Thus coefficients of degree at most two integrate exactly. For a pointwise positive matrix integrate against nonnegative Bernstein weights or test with vectors of affine polynomials whenever every resulting entry has degree at most two.

Use continuous piecewise affine nodal tests vanishing at and beyond \(13/5\) in the plane and \(R\) otherwise. Integration by parts holds by approximation, including at the origin for the density field \(g = r\psi\). For the additional planar tests with fixed nonnegative affine \(\psi\) on a cell \([a,b]\), \(r\psi\) is bounded above by its chord plus \(\max(0,-\psi')\,(b-a)^2/4\), by the quadratic interpolation identity. Both sides are nonnegative and may be squared. For signed nodal tests replace \(r^{2}\) by \(b^{2}\) on each cell \([a,b]\) in the whole positive quadratic form of §3.3. This preserves its mixed term. If \(|L(v)| \leq C + Q(v)\) for every coefficient vector \(v\), homogeneity gives \(Cz^{2} + zL(v) + Q(v) \geq 0\) for every real \(z\). This is precisely the block matrix with off-diagonal \(L/2\) used for variable tests.

For the tail \(r > R\), retain degrees \(j = 0,1,2\) for the leading-block fields and for \(U,H,K\). Their absolute values are at most \(u = U_{0}\) by Gram Cauchy--Schwarz and the contractions above. Thus their tail moments are bounded by \(M/R^{2 - j}\) since \(\mathcal{I}(r^{2}u) \leq M\). For the final column of \(L\) retain its zeroth moment, including the diagonal: \(\mathcal{I}(L_{\ast \ast}) = M\) and the absolute cross integral is at most \(\sqrt{M\mathcal{I}_{r > R}(u)}\). For \(G_{n}\), \(n = 1,2\), retain the first tail moment of the off-diagonal final column. Indeed the vectors \(f_{a,j} = D_{Q}^{- n}R_{a}W^{i}u_{j}\) satisfy \(\sum_{a,j} \lVert D_{\Omega}^{1/2}f_{a,j}\rVert^{2} \leq k\). Pointwise \(|G_{n,i \ast}| \leq \sqrt{u}\left(\sum_{a,j}|\langle e,f_{a,j}\rangle|^2\right)^{1/2}\), so weighted Plancherel gives
\[
  \mathcal{I}_{r > R}\left( r|G_{n,i \ast}| \right) \leq \sqrt{M\mathcal{I}_{r > R}(u)} \leq M/R.
\]
Young's inequality gives the affine bounds on both types of cross terms. Applying the same estimates with the left endpoint of each cell in place of \(R\) gives its coordinate bounds, together with \(L_{\ast \ast} \leq 1\) and \(G_{n, \ast \ast} \leq \min(1,r^{- 2})\) from the full Gram matrix. Unused tail coordinates may be assigned zero. In particular the tail energy of \(u\) is retained.

\subsection{Coupling the band currents}

Write \(A,B,C\) for the three bands of §2.3. Only transitions from \(A\) to \(C\) cross both cuts. We first identify the quantity that such a transition contributes to each current.

\noindent\textbf{The current identity.} Let \(P_{z} = P_{A}\) for \(z = a = 9/10\) and \(P_{z} = P\) for \(z = 1\). Put \(f_{z} = \lVert P_{z}e\rVert^{2}\) and \(d_{z} = \langle P_{z}e,\left( z - D_{\Omega} \right)P_{z}e\rangle\). In \(\left( I - P_{z} \right)T_{j}P_{z}\) multiply each matrix entry from energy \(X\) to energy \(Y\) by
\[
  c_{z}(X,Y) = 1 - 2(z - X)/(Y - X).
\]
Denote the resulting operator by \(R'_{z,j}\). We set \(c_z=0\) at \(X=Y\). By (2.2) equal energies have zero momentum entry, even when the cut splits an eigenspace. Since \(X \leq z \leq Y\), every nonzero entry has \(|c_{z}| \leq 1\). Equation (3.2) with weight \(z - X\) gives
\[
  \left( \partial_{r}d_{z} \right)/2 + rf_{z} = \text{ Re}\langle\left( I - P_{z} \right)e,R'_{z,\theta}P_{z}e\rangle.
\]
Indeed half the derivative contributes minus the internal current and an external current with multiplier \(- 2(z - X)/(Y - X)\). Integration by parts against the plane wave writes \(rf_{z}\) as the sum of the unweighted internal and external currents.

\noindent\textbf{The mixed term.} Fix a source band \(S\) and a receiving band \(R\). Form the columns \(\left( P_{R}T_{j}q_{S} \right)_{j}\) and, for each cut crossed upwards, \(\left( P_{R}R'_{z,j}q_{S} \right)_{j}\). Adjoin \(\left( \theta_{j}P_{R}e \right)_{j}\) to their real Gram matrix. Its last column contains the currents in the radial identity. By (3.1), columns with different sources have zero integrated inner product. For the transition \(A\) to \(C\), the integrated Gram of the raw column and the two filtered columns is
\[
  \int_{AC}\frac{1-Xt}{2}vv^{T}d\beta,\quad v = \left( 1,c_{a},c_{1} \right)^{T}.
\]
Indeed each momentum entry contributes \(\kappa b_{ij} = (1 - Xt)d\beta/2\) by Plancherel. In particular the mixed entry uses \(c_{a}c_{1}\) on the very same transition. For \(A\) to \(B\) keep just \(\left( 1,c_{a} \right)\), and for \(B\) to \(C\) just \(\left( 1,c_{1} \right)\). Pointwise, summing the raw gradient blocks over all receivers gives \(\operatorname{diag}(\langle q_{A},D_{\Omega}q_{A}\rangle,\langle q_{B},D_{\Omega}q_{B}\rangle)\) by the Dirichlet form. If \(H_{RS}=\operatorname{Re}\langle P_Re,T_\theta q_S\rangle\) is the raw current from \(S\) to \(R\), then \(H_{AB}=H_{BA}\) by symmetry and \(\sum_R H_{RS}=rf_S\) by integration by parts. We test the latter identity against affine functions on each cell and bound \(rf_S\) between the endpoint radii times \(f_S\) for the quadratic weights.

\noindent\textbf{Band and transition moments.} On every radial cell retain the moments of \(w = 1 - X\) of orders zero through five in each low band, against each Bernstein weight. On the tail use the weights \(1,r,r^{2}\). If the band has \(l \leq w \leq u\), integrate \((w - l){p(w)}^{2}\) and \((u - w){p(w)}^{2}\) for \(\deg p \leq 2\). Plancherel gives \(\mathcal{I}(r^{2}f_{S}) = e_{S}\).

Divide each of the three transition rectangles of §2.3 into \(16\times16\) boxes in the plane and \(12\times12\) otherwise. Assign each atom to one box, including atoms on grid lines, and use the closure to bound kernels there. A box of mass \(b\) contributes between \(bL\) and \(bU\) to any row whose kernel lies in \(\lbrack L,U\rbrack\) on that box. Use one mass per box throughout. In the balances of §2.3 an incoming contribution therefore lies between \(- bU\) and \(- bL\). For the planar trace row a lower bound suffices: for \(x_{0} \leq X \leq x_{1}\) and \(t_{0} \leq t \leq t_{1}\) use \(t_{0}/x_{1} + t_{0}^{2}\). For the mixed Gram use interval products for \((1 - Xt)c_{z}c_{z'}/2\), taking the raw multiplier as one. Bound \((z-X)t\) and \(1-Xt\) separately by their endpoint values, then intersect the filter interval with \([-1,1]\). If the gap can vanish use \([-1,1]\). Taking all products of endpoints encloses the mixed terms even when their sign changes.

\noindent\textbf{Inverse-energy Gram matrices.} In the plane we add the following matrices. Put \(E_{i} = \left( M_{j}W^{i}q \right)_{j}\) for \(i = 0,1,2\) and \(E_{\ast} = \left( \theta_{j}q \right)_{j}\). Set \(s_{i} = 1\) and \(s_{\ast} = r\). For each \(\ell = 0,1,2\) take the joint Gram of \(s_{i}D^{- 1/2}W^{\ell}E_{i}\) for all four indices and \(D^{1/2}W^{h}E_{i}\) for \(h = 0,1\), together with \(D^{1/2}W^{2}E_{\ast}\). Its entries use only §3.1 since \(D^{- 1}W^{2\ell} = D^{- 1} - \sum_{m = 0}^{2\ell - 1}W^{m}\). On each finite cell integrate this Gram and a second Gram also containing the vectors multiplied by the affine cell coordinate, except for the inverse-energy vector with index \(\ast\). This adds 84 matrices of radial degree at most two.

\noindent\textbf{The lower band.} By (1.1), \(m_A\le(1+1/\sigma)^\sigma a^\sigma\le C_0 a^{\lfloor\sigma\rfloor}\). Berezin's bounds \cite{ref2} for the first two Riesz means and Yang's inequality give
\[
\begin{aligned}
 am_A-e_A&\le a^{1+\lfloor\sigma\rfloor}/(\sigma+1),\\
 a^2m_A-2ae_A+v_A&\le 2a^{2+\lfloor\sigma\rfloor}/((\sigma+1)(\sigma+2)),\\
 a^2m_A-(2+2/\sigma)ae_A+(1+2/\sigma)v_A&\le0 .
\end{aligned}
\]
In the first two bounds we round the exponent down since \(a<1\). For the last, multiply (2.3) by \(2(a-X)^2\) and sum over \(X<a\). Each internal pair contributes \(2(2a-X-Y)b_{ij}\), while on an outgoing transition \((a-X)/(Y-X)\le1\). Completeness gives \(\sigma\sum_{X<a}(a-X)^2\le2\sum_{X<a}(a-X)X\).

\noindent\textbf{Inverse energies.} Form the two-column Gram \(J_{R}\) after applying the inverse square root of the receiving Laplacian to the raw columns. Its comparison with their ordinary Gram follows by bounding the inverse energy on that band. Its integral on an upward crossing inserts \(t\), and on a downward crossing inserts \(1/X\). Thus a downward box contributes at least its mass times \((1-x_1t_1)_+/(2x_1)\). For finite receiving bands, adjoining \(\left( \theta_{j}D_{\Omega}^{1/2}P_{R}e \right)_{j}\) recovers the same signed currents. The positive contraction in §2.3 gives \(\sum_{R}J_{R} \preccurlyeq \operatorname{diag}(f_{A},f_{B})\) by compression to \(q_{A},q_{B}\). Summing all four entries of \(J_{C}\) recovers \(G_{1,00}\). The raw Grams and currents on the two low receiving bands likewise recover \(K_{00}^{0}\) and \(H_{00}\).

\noindent\textbf{Weak tests.} Pair the radial identity with \(r\varphi\) for each nonnegative nodal function of §4.2. Its left side becomes
\[
  \int_0^\infty\left(r^2\varphi f_z-(d\varphi+r\varphi')d_z/2\right)d\,r^{d-1}\,dr .
\]
The boundary term vanishes at zero and at the end of the support. On a cell \(\lbrack l,u\rbrack\) let \(L\) be the chord of \(r^{2}\). Then \(L-(u-l)^2/4 \leq r^{2} \leq L\), since \(L - r^{2} = (r - l)(u - r)\). Multiplication by \(\varphi f_{z} \geq 0\) gives two rows involving only the retained moments. The resulting weak current at \(a\) is the sum of the currents received by \(B\) and \(C\) from \(A\). At one it is the current received by \(C\) from \(A\) and \(B\).

For each receiver take the joint integrated Gram of its crossing columns and its test vectors \(\left( r\varphi\theta_{j}P_{R}e \right)_{j}\). In the test-vector block replace \(r^{2}\) by \(u^{2}\) on the whole cell. Write \(f_{R} = \lVert P_{R}e\rVert^{2}\) for the receiving band. For coefficients \(s_{i}\) the added quadratic form is the integral of \(\left( u^{2} - r^{2} \right)f_{R}\left( \sum_{i}s_{i}\varphi_{i} \right)^{2}\), hence is nonnegative, including for signed combinations of tests. The mixed entries retain the actual weak currents.

For finite source and receiver, (3.1) identifies the first radial moment of the raw current with the integrated squared norm of its column. On the tail, Cauchy--Schwarz bounds the absolute first moment by \(C_0/R\). Indeed \(\mathcal I(r^2f_R)\le C_0\) for the receiving band, and the squared raw column is at most \(U_0\), whose tail integral is at most \(C_0/R^2\). We also retain the corresponding two-by-two Gram inequality.

Each raw or filtered column has integrated squared norm at most \(C_0\) by Plancherel, completeness and \(|c_z|\le1\) on each transition. The inverse-energy columns satisfy the same bound by the contraction of §2.3. Thus their integrated Gram entries are bounded in modulus by \(C_0\). The squared direction vector integrates to at most \(R^d\), and the test vector to at most \(R^d\) times the squared support radius. In the plane the weak current received by \(B\) uses only \(f_B\), so its test norm squared is at most \(M\) by the second moment. Hence 20 bounds all separately stored current coordinates there. For \(d\ge3\), \(R^d\le e^3\) and \(R\le2\), so 100 suffices.

\subsection{Rational verification}

The objective \(M = \mathcal{I}(U_{0})\) sums the three Bernstein moments on every finite cell and the zeroth tail moment. Each domain supplies a feasible vector by the preceding constructions. To bound its objective it suffices to add scalar inequalities and compensate for the residual coefficient in each coordinate.

Write the scalar inequalities as \(Az \leq b\), the equalities as \(Ez = d\), and the coordinate bounds as \(l_{j} \leq z_{j} \leq h_{j}\). Let \(c\) be the objective vector. For an affine positive matrix \(G(z) = G_{0} + \sum_{j}z_{j}G_{j}\), each rational test \(v\) contributes the scalar row \(- \sum_{j}\left( v^{T}G_{j}v \right)z_{j} \leq v^{T}G_{0}v\). For any \(y \geq 0\) and unrestricted \(s\), set \(e = c - A^{T}y - E^{T}s\). Then

\[
  c^{T}z \leq b^{T}y + d^{T}s + \sum_{j}\max(e_{j}l_{j},e_{j}h_{j}).\tag{4.1}
\]

This follows by writing \(c^{T}z = y^{T}Az + s^{T}Ez + e^{T}z\) and maximizing each residual term over its interval. In particular the tests and multipliers need no optimality property.

The \suppfile{dirichlet/model.py}{Fourier model} and the \suppfile{dirichlet/two_cutoffs.py}{band constraints} give 5365 coordinates and 1411 positive matrix constraints in each dimension from three to ten. In the plane the finer grid, trace tests and \suppfile{dirichlet/inverse_energy.py}{additional inverse-energy matrices} give 6457 coordinates and 1725 matrices. The \suppfile{dirichlet/two-cutoffs.json.gz}{planar data} and the data for dimensions \suppfile{dirichlet/higher-3.json.gz}{3}, \suppfile{dirichlet/higher-4.json.gz}{4}, \suppfile{dirichlet/higher-5.json.gz}{5}, \suppfile{dirichlet/higher-6.json.gz}{6}, \suppfile{dirichlet/higher-7.json.gz}{7}, \suppfile{dirichlet/higher-8.json.gz}{8}, \suppfile{dirichlet/higher-9.json.gz}{9} and \suppfile{dirichlet/higher-10.json.gz}{10} specify integer numerators for the multipliers and test vectors with a common positive denominator. For each row of Theorem 1 the rational upper bound \(U\) in (4.1) satisfies
\[
 U>0,\qquad U^2 c_d^{\,d}<1.
\]
Thus \(M^{-2/d}>c_d\), proving (1.2) by §2.1. \qed

In the \suppfile{dirichlet-eigenvalues-proof.zip}{standalone package} or the source archive's \texttt{anc/} directory, run \suppfile{dirichlet/verify.py}{\texttt{python3 verify.py}} or \suppfile{dirichlet/cross_check.py}{\texttt{python3 cross\_check.py}} with Python 3.11 or later and assertions enabled. Both use the same constraints. The first sums outer products before applying (4.1), the second expands each test separately and checks the radial weights by monomial integration. The standalone package includes a \suppfile{dirichlet/README.md}{guide to the constraints} and \suppfile{dirichlet/SHA256SUMS}{file hashes}.

\section{Volume of an eigenvalue cluster}

We prove Theorem 2 first when the bottom eigenvalue is close to \(\lambda_{k}\), then remove this restriction by spatial localization. Normalize \(\lambda_{k} = 1\) throughout. Write \(U = \left( u_{1},\ldots,u_{k} \right) = hv\) with \(h = |U|\), \(|v| = 1\) where \(h > 0\), and \(d\mu = h^{2}dx\). Orthonormality gives \(\int vv^{T}d\mu = I\) and \(\mu(\Omega) = k\). All angular quantities below carry weight \(h^{2}\) and are set to zero where \(h = 0\).

The arguments below may be carried out on bounded domains. Exhaustion by \(\Omega \cap B_{R}\) passes the quantitative estimate to finite-volume domains by min--max at each fixed index.

\noindent\textbf{The angular energy.} Put \(\delta = 1 - \lambda_{1}\). Expanding \(|\nabla U|^{2}\) and testing \(h\) in the Rayleigh principle gives
\[
  \mathcal{E} := \int h^{2}|\nabla v|^{2} = \sum_{j \leq k}\lambda_{j} - \lVert \nabla h\rVert^{2} \leq k\delta.
\]
For any Lipschitz vector function \(F\) on the unit sphere, \(g = hF(v)\) is in the Dirichlet form domain. Indeed its homogeneous extension is globally Lipschitz and vanishes at zero. Testing the eigenfunction equations with \(U|F(v)|^{2}\) and subtracting the expansion of \(|\nabla g|^{2}\) cancels the mixed derivative of \(h\). This gives
\[
  \int|\nabla g|^{2} = \int h^{2}|\nabla\left( F(v) \right)|^{2} + \int h^{2}\left( \sum_{j}\lambda_{j}v_{j}^{2} - |\nabla v|^{2} \right)|F(v)|^{2}.
\]
The identity holds on \(h > 0\) by the local chain rule and extends across \(h = 0\) since Sobolev gradients vanish almost everywhere on a level set.

\noindent\textbf{Mass in a projective cap.} For unit \(w\), integer \(m \geq 2\) and \(0 < \eta < 1\), put
\[
  a(w) = \int|\langle w,v\rangle|^{2m}d\mu,\quad b(w) = \max(a(w),\eta).
\]
Consider the positive operator \(T\) whose kernel is the Gram kernel of \(hv^{\otimes 2m}/\sqrt{b(v)}\), where the power denotes the tensor product of \(2m\) copies. Its trace is \(\int 1/b(v)d\mu\). The kernel is nonnegative, and applying it to \(h\sqrt{b(v)}\) gives \(ha(v)/\sqrt{b(v)} \leq h\sqrt{b(v)}\). The weighted Schur test on \(h > 0\) gives \(0 \preccurlyeq T \preccurlyeq I\).

For a unit tangent direction at \(w\), write \(z = \langle w,v\rangle\). By Cauchy--Schwarz,
\[
  |\partial a|^{2} \leq 4m^{2}a(w)\int|z|^{2m - 2}\left( 1 - z^{2} \right)d\mu \leq 8ma(w).
\]
Here \(|z|^{2m - 4}\left( 1 - z^{2} \right) \leq 1/(m - 1)\) and \(\int z^{2}d\mu = 1\). The derivative of the unit tensor has squared norm \(2m\) and is orthogonal to the tensor. Thus the squared derivative of \(w^{\otimes 2m}/\sqrt{b(w)}\) is at most \(2m/\eta + 2m/\eta^{2}\). The composition identity bounds the form energy of \(T\) by its trace plus \(\left( 2m/\eta + 2m/\eta^{2} \right)k\delta\). We may assume \(A\le V_d k\), since otherwise the volume bound holds immediately. For small \(\delta\) we choose \(m,\eta\) below so that the last term is at most \(k\). The Berezin--Li--Yau inequality for a positive contraction gives
\[
  \frac{d}{d + 2}W_{d}A^{- 2/d}\left( \text{Tr }T \right)^{1 + 2/d} \leq \text{ Tr }T + k.
\]
Indeed its Fourier density has mass \(\text{Tr }T\) and is bounded by \(A/(2\pi)^{d}\) by Bessel's inequality. It follows that \(\text{Tr }T \leq C_{d}k\). In particular \(\mu\{ a(v) < \eta\} \leq C_{d}\eta k\). This is where the estimate becomes independent of the rank.

\noindent\textbf{Disjoint trial functions.} We use a random partition of the directions, as in higher-order Cheeger inequalities \cite{ref9}. The tensor estimate controls the number of neighboring centers in terms of \(\eta\) alone. Use open balls for the projective distance \(d_{\pm}(w,v) = \min(|w - v|,|w + v|)\). For \(r \leq 1/8\) take \(m = 1 + \lceil r^{- 2}\log(2/\eta)\rceil\). Outside the radius-\(r\) cap, \(|\langle w,v\rangle| \leq 1 - r^{2}/2\). Integrating the remaining quadratic power shows \(a(w) \leq \mu(B(w,r)) + \eta/2\). Conversely Parseval gives \(\mu(B(w,R)) \leq \left( 1 - R^{2}/2 \right)^{- 2}\) for \(R < \sqrt{2}\). A maximal \(2r\)-separated family among the good directions \(a \geq \eta\) therefore covers them at radius \(2r\). Its disjoint radius-\(r\) caps each have mass at least \(\eta/2\). At most \(4/\eta\) centers can lie within \(5r\) of any direction, by the upper cap bound at \(6r\).

Order the centers uniformly at random and choose \(R\) uniformly on \(\lbrack 3r,4r\rbrack\). With \(B = 1 + \log(4/\eta)\) and \(s = \eta r/(2B)\) define the cutoff of center \(i\) to be the minimum of one, \(\left( R - d_{i} \right)_{+}/s\), and \(\left( d_{j} - R \right)_{+}/s\) over earlier centers \(j\), where \(d_{i}\) is distance to center \(i\). These are disjoint, \(1/s\)-Lipschitz cutoffs. The probability of a transition at any point is at most \(2Bs/r\). Indeed if \(N(t)\) counts centers within \(t\), the earliest center within \(R + s\) is uniform there. When \(N(R - s) > 0\), its probability of missing the inner cap is at most \(\log N(R + s) - \log N(R - s)\). Integration over \(R\) bounds the contribution by \((2s/r)\log(4/\eta)\), using \(\log\max(1,N)\), and the interval where the first center is within \(s\) of \(R\) costs at most \(2s/r\). At a good point a center exists within \(2r\), so the same estimate bounds the probability that no cutoff equals one.

Multiply the cutoffs by \(h\) and write \(m_{i},E_{i},V_{i}\) for their squared masses, energies and positivity-set volumes. Then \(m_{i} \leq m_{0} = \left( 1 - 8r^{2} \right)^{- 2}\) and \(\mathbb{E}\sum_{i}m_{i} \geq k\left( 1 - C_{d}\eta \right)\). The composition identity and the transition probability give \(\mathbb{E}\sum_{i}E_{i} \leq k\left( 1 + 4B^{2}\delta/\left( \eta r^{2} \right) \right)\): only a cutoff in transition can contribute angular energy. By Faber--Krahn for Sobolev functions via rearrangement \cite{ref15}, Hölder, and \(\sum_{i}V_{i} \leq A\),
\[
  \sum_{i}E_{i} \geq V_{d}^{2/d}\sum_{i}m_{i}V_{i}^{- 2/d} \geq V_{d}^{2/d}\frac{\left( \sum_{i}m_{i} \right)^{1 + 2/d}}{m_{0}^{2/d}A^{2/d}}.
\]
Zero masses may be omitted. Jensen's inequality now yields
\[
  A/k \geq V_{d}\frac{\left( 1 - C_{d}\eta \right)_{+}^{(d + 2)/2}\left( 1 - 8r^{2} \right)^{2}}{\left( 1 + 4B^{2}\delta/\left( \eta r^{2} \right) \right)^{d/2}}.
\]
Set \(\eta = r^{2} = C\delta^{1/3}\log^{2/3}(2/\delta)\) for a sufficiently large absolute \(C\). Then \(m = O\left( \log(2/\delta)/\eta \right)\), the required energy condition holds, and \(B^{2}\delta/\left( \eta r^{2} \right) = O(\eta)\). We obtain \(A/k \geq V_{d} - O_{d}\left( \delta^{1/3}\log^{2/3}(2/\delta) \right)\). For \(\delta = 0\) send \(\eta = r^{2}\) to zero.

\noindent\textbf{From the bottom to the mean.} Put \(\varepsilon = 1 - m_{k}\), so \(\operatorname{Tr}\bigl((1-D_\Omega)_+\bigr) = k\varepsilon\). For small \(x,y > 0\) use cubes on a grid of spacing \(l = w/y\), with overlap width \(w = \pi\sqrt{d}/\left( 2\sqrt{x} \right)\). Tensor products of complementary sine and cosine cutoffs across each overlap give \(\sum\chi_{i}^{2} = 1\) and \(\sum|\nabla\chi_{i}|^{2} \leq x\). Each localized function lies in \(H_{0}^{1}\left( \Omega_{i} \right)\) for \(\Omega_{i} = \Omega \cap Q_{i}\): the cutoffs vanish linearly on the cube boundary and compactly supported approximants can be cut off in shrinking boundary strips. The IMS identity and min--max applied to \(u \mapsto \left( \chi_{i}u \right)_{i}\) give \(\sum N_{\Omega_{i}}(1 + x) \geq k\). A grid translation has \(\sum|\Omega_{i}| \leq (1 + y)^{d}A\) by averaging the coverage multiplicity.

Discard cubes with first eigenvalue below \(1 - x\). Their normalized ground states have frame bound \(2^{d}\) by support overlap, and each pairs with \(\left( 1 - D_{\Omega} \right)_{+}\) to at least \(x\). There are at most \(2^{d}k\varepsilon/x\) such cubes. By (1.1) each contributes at most \(C_{d}l^{d}\) eigenvalues at most \(1 + x\). In every retained cube with nonzero count the first and last counted energies have ratio at least \((1 - x)/(1 + x)\). Applying the bottom-eigenvalue bound there, rescaling, and summing gives
\[
  A/k \geq V_{d} - O_{d}\left( x^{1/3}\log^{2/3}(2/x) + y + \varepsilon x^{- 1 - d/2}y^{- d} \right).
\]
Choose \(x = \varepsilon^{6/(8 + 5d)}\log^{- 4(d + 1)/(8 + 5d)}(2/\varepsilon)\) and \(y = x^{1/3}\log^{2/3}(2/x)\). All three terms have the order asserted in Theorem 2. At zero deficit all first \(k\) eigenvalues coincide. For deficits bounded away from zero enlarge \(C_{d}\). A union of \(k\) congruent balls attains the limiting constant exactly.

\section{Equality in the cluster limit}

Assume the hypotheses of Theorem 3 and normalize \(\lambda_{k_{n}} = 1\). Denote the resulting Dirichlet Laplacian by \(D_{n}\).

\noindent\textbf{Selecting the cluster.} The measures \(\nu_{n} = k_{n}^{- 1}\sum_{j}\delta_{\lambda_{j}}\) have \(\nu_{n}\left( \lbrack 0,E\rbrack \right) \leq CE^{d/2}\) by (1.1). On a vaguely convergent subsequence their limit \(\nu\) has zero mass below one by the mean deficit and an atom of mass \(a \geq 1\) at one. Take spectral projections \(P_{n}\) below or at \(1 + \delta_{n}\), where \(\delta_{n} \downarrow 0\) slowly enough that the ranks \(K_{n}\) satisfy \(K_{n}/k_{n} \rightarrow a\) (diagonalize over continuity points above one). Their first \(K_{n}\) eigenvalues still have mean tending to one: the initial \(k_{n}\) have this property and every additional energy lies in \(\left\lbrack 1,1 + \delta_{n} \right\rbrack\). Applying Theorem 2 at \(K_{n}\) gives \(\liminf|\Omega_{n}|/K_{n} \geq V_{d}\), so \(a = 1\).

Spectral calculus gives
\[
  \lim\limits_{t \rightarrow \infty}\limsup\limits_{n}K_{n}^{- 1} \lVert P_{n} - e^{t}\exp( - tD_{n})\rVert_{\mathrm{HS}}^2 = 0.
\]
Indeed the selected normalized spectral measures tend to the unit atom at one, and for fixed \(t\) the remaining integral tends to \(\int_{(1,\infty)}\exp( - 2t(s - 1))d\nu(s)\). Polynomial counting growth controls the tails. The Dirichlet heat kernel lies between zero and the free Gaussian \(G_{t}\) \cite{ref14}. It follows that the kernel \(p_{n}\) of \(P_{n}\) has \(\lVert \left( p_{n} \right)_{-}\rVert_{2} = o\left( \sqrt{K_{n}} \right)\), and that its squared mass per rank at \(|x - y| > R\) tends to zero as \(R \rightarrow \infty\) after \(n \rightarrow \infty\). For the latter, the Gaussian contribution is bounded by \(2e^{2t}|\Omega_{n}|\int_{|z| > R}G_{t}^{2}dz/K_{n}\) for each fixed \(t\). The densities \(\rho_{n} = p_{n}(x,x)\) are uniformly bounded, by localizing \(P_{n} \preccurlyeq e^{1 + \delta_{n}}\exp( - D_{n})\) and taking traces.

\noindent\textbf{Selecting disjoint regions.} For a real rank-\(K\) projection use the frame \(v = U/\sqrt{\rho}\) with \(d\mu = \rho dx\), and put \(b(x,y) = \langle v(x),v(y)\rangle\). Thus \(p = \sqrt{\rho(x)\rho(y)}b\) and \(\iint b^{2}d\mu d\mu = K\). We claim that for the projections just selected
\[
  Q_{+} = K^{- 1}\iint b_{+}^{4}d\mu d\mu \rightarrow 1.
\]
To see this put \(\chi = \exp( - |x - y|^{2}/R^{2})\) and \(L_{R} = K^{- 1}\iint(1 - \chi)p^{2}dxdy\). The kernel \(\chi p\) is an average of unitary modulation conjugates of the projection. Testing the contraction on \(\sqrt{\rho}\) gives \(\iint\chi bd\mu d\mu \leq K\). Use \(b^{2}\left( 1 - b^{2} \right) \leq 2\left( b - b^{2} \right) + 4b_{-}\) under \(\chi\) and bound the complementary part by \(KL_{R}\). This bounds \(1 - K^{- 1}\iint b^{4}d\mu d\mu\) by \(3L_{R} + C_{d}R^{d/2} \lVert \rho\rVert^{1/2}_{\infty} \lVert p_{-}\rVert_{2}/\sqrt{K}\) by Cauchy--Schwarz. The difference between the two fourth moments is at most \(\lVert p_{-}\rVert^{2}_{2}/K\). First fix \(R\), then let it increase, using the spatial tail estimate.

Sample \(K\) frame vectors with density \(\det\left\lbrack b\left( y_{i},y_{j} \right) \right\rbrack/K!\) against \(\mu^{K}\). The determinant integration formula and \(\int vv^{T}d\mu = I\) give void probability \(\det(I - C_{E})\) for \(C_{E} = \int_{E}vv^{T}d\mu\) \cite{ref8}. Thus the probability of hitting \(E\) is at least \(\langle w,C_{E}w\rangle\) for any unit \(w\). Use \(w = v(x)\) and \(E = \{ y:b_{+}(x,y)^{2} > t\}\), then integrate over \(0 < t < 1\) and over \(x\). Some sample satisfies \(\int\max\limits_{i}b_{+}\left( x,y_{i} \right)^{2}d\mu(x) \geq KQ_{+}\). Assign each point to a maximizing index, breaking ties in index order. The resulting disjoint regions \(E_{i}\) and normalized columns \(g_{i} = p\left( \cdot ,y_{i} \right)/\sqrt{\rho(y_{i})}\) satisfy
\[
  \sum_{i}\int_{E_{i}}\left( g_{i} \right)_{+}^{2} \geq KQ_{+},\quad \lVert \nabla g_{i}\rVert^{2} \leq \lambda_{K}.
\]

\noindent\textbf{Recovery of the balls.} Suppress \(n\). After discarding \(o(K)\) indices the squared mass of \(\left( g_{i} \right)_{+}\) on \(E_{i}\) exceeds \(1 - \eta_{n}\) uniformly, for some \(\eta_{n} \rightarrow 0\). For regions of volume at most \(2V_{d}\) truncate \(w_{i} = \left( g_{i} - t_{n} \right)_{+}\) with \(t_{n} \rightarrow 0\) and \(\eta_{n}/t_{n}^{2} \rightarrow 0\). Then \(\lVert w_{i} - g_{i}\rVert_{2} = o(1)\) and \(|\{ w_{i} > 0\} \smallsetminus E_{i}| \leq \eta_{n}/t_{n}^{2}\). The open set \(A_{i} = \{ g_{i} > t_{n}\}\) supports \(w_{i}\) in \(H_{0}^{1}\left( A_{i} \right)\): first truncate at \(t_{n} + s\), take minima with nonnegative compactly supported form approximants to \((g_i-t_n-s)_+\) in \(\Omega_{n}\), and let \(s \downarrow 0\). Interior continuity puts the approximating supports inside \(A_{i}\). Faber--Krahn and the energy bound give \(|A_{i}| \geq V_{d} - o(1)\). Hence all retained regions have \(|E_{i}| \geq V_{d} - o(1)\), including the larger ones automatically. Disjointness bounds their total volume by \(|\Omega_{n}| = K\left( V_{d} + o(1) \right)\). Discarding another \(o(K)\) indices leaves \(|E_{i}| = V_{d} + o(1)\) uniformly, so the truncation applies to each of them.

Now \(|A_{i} \bigtriangleup E_{i}| = o(1)\), and \(\lambda_{1}\left( A_{i} \right) \leq 1 + o(1)\) by the Rayleigh quotient of \(w_{i}\). Quantitative Faber--Krahn stability \cite{ref10} gives \(|A_{i} \bigtriangleup B_{r_{d}}\left( z_{i} \right)| = o(1)\) uniformly. The comparison balls have pairwise intersection volumes \(o(1)\) because the \(E_{i}\) are disjoint. Their center separations are consequently at least \(2r_{d} - o(1)\). Shrinking all radii by the same \(o(1)\) gives disjoint balls whose union differs from \(\Omega_{n}\) by \(o\left( k_{n} \right)\) in volume. This proves the geometric assertion.

\noindent\textbf{Recovery of the spectrum.} Translate each \(w_{i}\) by its center. The translated functions converge in \(H^{1}\) to the normalized positive ground state \(\varphi\) of \(B = B_{r_{d}}\), uniformly over retained indices. Indeed their \(H^{1}\) bounds give a uniform \(L^{p}\) bound for some \(p > 2\), hence vanishing squared mass off \(B\) by the symmetric-difference estimate. Local Rellich compactness gives a normalized nonnegative limit supported on the closed ball and thus in \(H_{0}^{1}(B)\). Its energy is at most one, forcing the unique ground state, and convergence of the gradient norms gives strong convergence. The same holds for \(g_{i}\) by their \(L^{2}\) proximity and energy bound. This subsequence argument applies to any choice of retained indices.

At a continuity point \(E\) of \(N_{B}\), approximate the first \(N_{B}(E)\) eigenfunctions by compactly supported smooth functions in \(B\) spanning a space of maximal Rayleigh quotient below \(E\). Divide each test by \(\varphi\), translate it to \(z_{i}\), and multiply by \(g_{i}\). Strong \(H^{1}\) convergence preserves the strict quotient bound for each finite block. The blocks have disjoint support for large \(n\), hence \(\liminf N_{\Omega_{n}}(E)/k_{n} \geq N_{B}(E)\) by min--max.

For the upper bound on heat traces put \(x_m=x_0\) and define
\[
  I_m(U)=\int_{U^m}\prod_{j=0}^{m-1}G_{t/m}(x_{j+1}-x_j)\,dx_0\cdots dx_{m-1},
\]
where \(G_s\) is the free heat kernel for \(\exp(s\Delta)\). For fixed \(x_0\in U\) the inner integral is \(G_t(0)\) times the probability that a free bridge from \(x_0\) to \(x_0\) lies in \(U\) at the intermediate mesh times. Killing on exit gives \(\operatorname{Tr}\exp(-tD_\Omega)\le I_m(\Omega)\). Replacing one indicator at a time and integrating the remaining kernels by convolution gives

\[
  |I_{m}(U) - I_{m}(V)| \leq mG_{t}(0)|U \bigtriangleup V|.
\]
Thus \(I_m(\Omega_n)=I_m(U_n)+o(k_n)\) for fixed \(m\).

For uniformity in the number of balls, translate one center to zero and consider all locally finite configurations with radii \(r \in \left\lbrack r_{d}/2,2r_{d} \right\rbrack\) and spacing at least \(2r\). These form a compact family for vague convergence of the center counting measures and ordinary convergence of the radii by separation and diagonal extraction. At fixed \(m\) the contribution from the central ball varies continuously by dominated convergence. The indicators converge off the limiting spheres and the intermediate positions have densities. Along dyadic \(m\) the contributions decrease to the heat trace of the central ball. Indeed a path passing every dyadic test stays in the union of closed balls. Their countably many tangencies are polar in \(d \geq 2\). At any other boundary hit, Brownian motion crosses the tangent plane arbitrarily soon by the strong Markov property, and thus visits the open exterior. The same holds for a bridge by local absolute continuity before its endpoint. The limiting heat trace is continuous in \(r\) by scaling. Dini's theorem gives uniform convergence over the configurations. Summing the contributions and then sending \(m\) to infinity proves the heat-trace upper bound per rank.

The counting liminf gives the reverse heat-trace inequality by Fatou applied to \(t\int e^{- tE}N(E)dE\). Polynomial counting growth controls exponential tails, so every vague subsequential limit has the ball's Laplace transform for all \(t > 0\). Uniqueness gives convergence at every continuity point. The subsequence criterion gives both conclusions for the original sequence (for the ball unions apply it to the infimum of the combined count, radius and relative-volume errors). \qed

\appendix
\section{Two sharpness comparisons}

\noindent\textbf{Scalar Fourier constraints.}

In the planar relaxation of Wang and Xie \cite[Remark 4.3]{ref7}, let \(s=r^2\). The scalar constraints are \(0\le g\le f\le\min(1,1/s)\) and
\(\sqrt{s}f\le\sqrt{fg}+\sqrt{(1-f)(f-g)}\).
The mass is \(\int f\,ds\) and the deficit \(\int((s-1)f+g)\,ds\) must be nonpositive. Take
\[
  (f,g) = \begin{cases}
(1 - s/4,sf/4) & 0 \leq s \leq 1 \\
\left( (25 - s)/(25 + 15s),sf/25 \right) & 1 < s \leq 43/20 \\
(0,0) & \text{ otherwise}
\end{cases}.
\]
On either nonzero interval \(\sqrt{s}f = \sqrt{fg} + \sqrt{(1 - f)(f - g)}\) by substitution, and \(0 \leq g \leq f \leq \min(1,1/s)\) (on the second interval \(sf \leq 1\) reduces to \((s - 5)^{2} \geq 0\)). Put \(l = \log(229/160)\). The mass and integrated deficit are respectively
\[
  \begin{gathered}
    7/8 - 23/300 + (16/9)l,\\
     - 17/48 - (13/375)(1449/400) + (431/225)(23/20) - (656/135)l.
  \end{gathered}
\]
The bound \(l > 2\left( a + a^{3}/3 \right)\) with \(a = 69/389\) puts the mass above \(10/7\) and the deficit below zero. Denote by \(J_0(b)\) the integral of the pointwise supremum of \((b-s)f-g\) over the scalar constraints just stated. Thus \(J_{0}(b) \geq \int\left( (b - s)f - g \right)ds \geq (b - 1)\int fds\) for every \(b > 1\). Even after optimization the scalar coefficient is below \(0.7\).

A \suppfile{dirichlet/barrier.py}{rational example} on 40 annuli has reciprocal mass \(0.73207429478\ldots\). It satisfies both scalar Cauchy--Schwarz constraints, Speciel's bound \(1/\int f\,ds\ge 2m/(4m-1)\) with \(m\) the mean energy \cite{ref6} and six moment identities for signed momentum, the first two energy moments, compressed gradient energy and its mixed moment with the energy. The script checks these scalar conditions only.

\noindent\textbf{Distance to a positive projection.} For a real rank-\(K\) projection let \(Q_{+}\) be the fourth-order frame integral of §6. If \(d_{+}\) is the infimum of the squared Hilbert--Schmidt distance per rank to projections onto \(K\) disjoint normalized nonnegative functions, then
\[
  2\left( 1 - Q_{+}^{1/4} \right) \leq d_{+} \leq 2\left( 1 - Q_{+} \right).
\]
For the upper bound use the sample of §6 and normalize the positive part of each \(g_{i}\) on its assigned region. Each has positive mass since almost surely the sample vectors are independent and in the support of the frame measure, so \(i\) wins on a neighborhood of its vector. The resulting projection has trace overlap at least \(KQ_{+}\). Conversely for any admissible family \(f_{i}\) on disjoint \(E_{i}\), set \(a_{i} = \lVert Pf_{i}\rVert^{2}\). Applying Cauchy--Schwarz twice to the kernel pairing of \(f_{i}/\sqrt{\rho}\) gives \(a_{i}^{4} \leq {\mu(E_{i})}^{2}\iint_{E_{i}^{2}}b_{+}^{4}d\mu d\mu\). Hölder and \(\sum\mu(E_{i}) \leq K\) give \(Q_{+} \geq \left( \sum a_{i}/K \right)^{4}\). Use the identity for the squared distance, \(2K - 2\sum a_{i}\).

For a rank-one projection onto a unit vector with equal positive and negative squared masses, \(Q_{+} = 1/2\) and \(d_{+} = 1\). For the lower envelope fix \(0 \leq a \leq 1\) and use \(K\) disjoint probability spheres in \(e_{i}^{\perp} \subset \mathbb{R}^{K}\), with frame \(\sqrt{a}e_{i} + \sqrt{1 - a}w\) on sphere \(i\). Summing the covariances gives \(I\). Within one sphere the inner product of two independent frame vectors tends in mean square to \(a\). Across different spheres its fourth moment is \(O\left( K^{- 2} \right)\): each coordinate of a uniform sphere vector in dimension \(m\) has fourth moment \(3/\left( m(m + 2) \right)\), and conditioning on one vector gives the same bound for the mixed inner product. Thus \(Q_{+} \rightarrow a^{4}\). Projection onto the \(K\) sphere indicators has trace overlap \(Ka\). The lower bound and this competitor squeeze \(d_{+}\) to \(2(1 - a)\), including values arbitrarily close to zero.

\end{document}